\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.12in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,61,90}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={Infinite branching in quadratic prime chains}]{hyperref}
\usepackage{fancyhdr}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\PP}{\mathbb P}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\G}{\mathcal G}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Sf}{\mathfrak S}
\newcommand{\E}{\mathbb E}
\newcommand{\jac}[2]{\left(\frac{#1}{#2}\right)}
\newcommand{\vphi}{\varphi}
\newcommand{\ex}{\mathrm e}
\DeclareMathOperator{\Li}{Li}
\DeclareMathOperator{\lcm}{lcm}
\title{\bfseries Infinite branching in quadratic prime chains}
\hypersetup{pdfauthor={Sami Gashi}}
\author{Sami Gashi\\[-1pt]\small Independent Researcher \enspace$\cdot$\enspace
\href{https://orcid.org/0009-0001-8811-0399}{\small ORCID 0009-0001-8811-0399}}
\date{\small Research manuscript for review \enspace$\cdot$\enspace 1 January 2027}
\begin{document}
\maketitle
\vspace{-1.4em}

\begin{abstract}
Using the Type II estimate of Grimmelt, Merikoski, Pandey and Pascadi, we show that starting with almost every prime $p$ in a large dyadic interval, one can
choose a prime of the form $p+k^2$ or $p+k(k+1)$, with $k\asymp p$,
and repeat indefinitely. We obtain simultaneous branching for any fixed
finite family of admissible rules $k^2+bk+ap+c$. At every retained prime
each rule offers $\gg p/(\log p\log\log p)$ retained successors. We separate the effect of a possible exceptional character from a
remainder supported on a stretched-exponentially small fraction of the
shifts. A sieve for primitive binary quadratic forms controls products of
two large primes uniformly in the determinant. Rescaling the intervals
links successive representations in a conjecture of Sun, with both
trivial representations excluded at each step.
\end{abstract}

\section{Branching at the scale of the current prime}

Let $\PP$ denote the primes. A rule is a polynomial
\begin{equation}\label{rules}
 Q_i(p,k)= k^2+b_i k+a_i p+c_i,\qquad
 b_i\in\{0,1\},\quad a_i\in\ZZ_{>0},\quad c_i\in\ZZ.
\end{equation}
If $b_i=1$ we require $a_i+c_i$ odd, since $k(k+1)$ is always even.
Fix a finite nonempty family of such rules. Fix also $\lambda>0$, and put
\[
 X_0=X,\qquad X_{j+1}=\lambda^2 X_j^2,\qquad I_j=[X_j,2X_j],
 \qquad \mathcal K(P)=\big(\tfrac{21}{20}\lambda P,\tfrac54\lambda P\big).
\]
For all sufficiently large $X$, any $p\in I_j$ and $k\in\mathcal K(X_j)$
give $Q_i(p,k)\in I_{j+1}$, since $1<(21/20)^2<(5/4)^2<2$.
All counts of $k$ are over integers. Constants may depend on the family
and on $\lambda$.

\begin{theorem}\label{main}
For all sufficiently large $X$ there exist sets
$\G_j\subseteq I_j\cap\PP$, $j\ge0$, with the following properties.
For every fixed $A>0$,
\begin{equation}\label{missing}
 \#\big((I_j\cap\PP)\setminus\G_j\big)\ll_A X_j/(\log X_j)^A .
\end{equation}
For every $p\in\G_j$ and every rule $i$,
\begin{equation}\label{degree}
 \#\{k\in\mathcal K(X_j): Q_i(p,k)\in\G_{j+1}\}
 \gg \frac{X_j}{\log X_j\log\log X_j}.
\end{equation}
The estimates are uniform in $j$. For the single rule $p+k^2$,
the bound in \eqref{missing} can be replaced by
$O(X_j\exp(-c(\log X_j)^{1/10}))$ for some $c>0$.
\end{theorem}

Distinct $k$ give distinct successors for a fixed rule. The sets are
chosen once, before the chain starts. At every step the next rule may
depend on the entire preceding path. In particular one can alternate
square gaps and gaps of the form $k(k+1)$, with the next prime comparable
to the square of the current one. Nothing requires consecutive primes in
the usual ordering. For $\lambda=1$ the offsets lie between $1.05X_j$
and $1.25X_j$. The weaker lower bound $\gg X_j/\log^2 X_j$ follows
without the high moment estimate in Lemma~\ref{product}.

For a positive integer $n$ call $(n,u)$ a representation if
$0\le u\le n$ and both $n+u$ and $n+u^2$ are prime.
Sun \cite[Conjecture 2.18]{Sun} asks for a representation for every $n$.

\begin{corollary}\label{sun}
Take $\lambda=1/4$ and the rule $p+k(k+1)$. The sets in
Theorem~\ref{main} may be chosen so that \eqref{degree} holds with the
additional conditions that $n=p-k-1$ and $n+1$ are composite.
Consequently each $p_0\in\G_0$ starts an infinite sequence of
representations $(n_j,u_j)$ satisfying
\[
 2\le u_j<n_j,\qquad n_j+u_j=p_j,\qquad
 n_j+u_j^2=p_{j+1}=n_{j+1}+u_{j+1}.
\]
\end{corollary}
Indeed $u_j=k+1$ has $2u_j<p_j$ in this range. The composite
conditions rule out both $u=0$ and $u=1$ on the same row. Here the rows
are determined by the choices along the chain. The corollary leaves open
the existence question for a prescribed row or a prescribed initial prime.

\begin{example}
Starting at $67$ gives the following finite chain. In each row, $n$ and
$n+1$ are composite. The final column supplies the third entry of the
following row whenever that row is displayed.
\begin{center}
\begin{tabular}{rrrr}
\toprule
$n$ & $u$ & $n+u$ & $n+u^2$\\
\midrule
$49$ & $18$ & $67$ & $373$\\
$298$ & $75$ & $373$ & $5\,923$\\
$4\,845$ & $1\,078$ & $5\,923$ & $1\,166\,929$\\
$891\,648$ & $275\,281$ & $1\,166\,929$ & $75\,780\,520\,609$\\
\bottomrule
\end{tabular}
\end{center}
The Lean theorem \texttt{Sun.Examples.four\_rows} checks the four
representations, including primality and the exclusions. The corollary
does not guarantee that this particular path continues.
\end{example}

\subsection*{Background and method}
Lyall and Rice \cite{LR} count prime pairs with polynomial differences.
Tao and Ziegler \cite[Corollary 1.5]{TZ} imply the existence of prime
patterns for any fixed finite word in the two steps $m^2$ and $m(m+1)$.
Use zero and the successive partial sums of the steps. Their quadratic
coefficients are distinct and $m=0$, with initial value $1$, passes
every local test. In Section~\ref{smaller} we also deduce infinite
branching for square steps with $k\asymp p^\theta$, $1/2<\theta<1$,
from an earlier theorem of Baier and Zhao. The point here is to retain
branching with $k\asymp p$ over infinitely many specified scales.

For an output ceiling $N$, Grimmelt, Merikoski, Pandey and Pascadi
\cite[Theorems 1.1 and 1.2]{GMPP} give an almost-all asymptotic for
the von Mangoldt count on $x^2+h$ when the shift ceiling is
$N^{1/2-o(1)}$, and a lower bound down to $N^{2/5}$. Their stated
exceptional fractions save any fixed power of $\log N$. One also needs
care in passing to $p+k(k+1)$, since the completed square gives four
times the candidate prime.

Our deduction uses Proposition 2.4 of that preprint as an external
theorem. We state the precise estimate in Section~\ref{transfer}.
We do not use its specialized Type I estimates, Propositions 2.2 and
2.3. A one-step estimate outside $O_A(X/\log^A X)$ shifts
for each fixed $A$ would suffice for a fixed number of steps.
Example~\ref{forest} explains the problem with unbounded depth.
We handle the possible real character by congruences \emph{before}
propagating errors across levels. The remaining exceptional set is much
smaller. The dependence on Siegel's theorem makes the general bounds
ineffective.

Throughout, $\ell$ denotes a prime in products and local tests,
$\omega(d)$ counts distinct prime factors, $\tau(d)$ counts divisors,
and $\jac{u}{d}$ is the Jacobi symbol for odd $d$, with value $1$ at
$d=1$. We write $\ex(x)=\exp(2\pi i x)$ and
$\ex_d(x)=\ex(x/d)$. We use the classical Mertens estimates
$\sum_{\ell\le z}(\log\ell)/\ell=\log z+O(1)$ and
$\prod_{\ell\le z}(1-1/\ell)\asymp1/\log z$. Both follow by partial
summation from the prime number theorem with its classical error term
\cite[Theorem 8.7]{Kedlaya}. We also use $\tau(n)\ll_\epsilon n^\epsilon$
for each $\epsilon>0$, since $j+1\le\ell^{j\epsilon}$ for every $j\ge1$
at all sufficiently large primes, and the remaining primes each cost
a bounded factor.

\section{Two exceptional sets and pruning to infinite depth}\label{descent}

At a single scale let $L=\log X$, $T=L^{1/10}$, $D=\exp(40T)$.
Take $b=0$ or $1$, and let $t$ run over the integers in
$[\alpha X,\beta X]$ for fixed $0<\alpha<\beta$, restricted to odd $t$
when $b=1$. Write
\begin{equation}\label{defh}
 \kappa=4^b,\quad h=\kappa t-b,\quad Q_t(k)=k^2+bk+t,\qquad
 \kappa Q_t(k)=(2^b k+b)^2+h .
\end{equation}
Define the finite product
\begin{equation}\label{singular}
 \Sf(h)=2^b\prod_{2<\ell<X^{1/8}}
          \left(1-\frac{\jac{-h}{\ell}}{\ell-1}\right).
\end{equation}
Mertens' estimates give $L^{-1}\ll\Sf(h)\ll L$ uniformly, since
$1-1/(\ell-1)=(1-1/\ell)(1-1/(\ell-1)^2)$.

\begin{proposition}[One step]\label{step}
At each scale one can choose an exceptional list, empty or consisting
of a single odd squarefree integer $d_*$ common to both choices of $b$,
such that any listed integer satisfies
\begin{equation}\label{size}
 L^A\ll_A d_*\le D\qquad\text{for every fixed }A>0.
\end{equation}
Exclude shifts satisfying
\begin{equation}\label{obstruction}
 (h,d_*)>\sqrt{d_*}
\end{equation}
if this integer is listed. Apart from $O(X\exp(-cT))$ further
shifts, for some $c>0$, one has
\begin{equation}\label{stepbound}
 \#\{k\in\mathcal K(X):Q_t(k)\in\PP\}\gg
   \frac{X\Sf(h)}{L},\qquad \Sf(h)\gg\frac1{\log L}.
\end{equation}
For $\lambda=1/4$, $b=1$ and $t=p\in[X,2X]\cap\PP$, the first
estimate still holds on requiring $p-k-1$ and $p-k$ to be composite.
\end{proposition}

Sections~\ref{transfer}--\ref{finish} prove the proposition.
We first give the entire deduction from it.

\begin{proof}[Proof of Theorem~\ref{main} and Corollary~\ref{sun} from Proposition~\ref{step}]
Choose $\alpha,\beta$ to include every $t=a_i p+c_i$ for
$p\in[X,2X]$ at every sufficiently large scale. At level $j$ abbreviate
$P=X_j$, $L_j=\log P$. Call a prime obstructed if \eqref{obstruction}
holds for at least one of its rules. For each divisor $d\mid d_*$
with $d>\sqrt{d_*}$ the congruence
\[
  \kappa_i(a_i p+c_i)-b_i\equiv0\pmod d,\qquad \kappa_i=4^{b_i},
\]
occupies at most $\kappa_i a_i$ residue classes of $p$. Thus the
fraction of obstructed integers, normalized by $P$, is
$\ll d_*^{-1/2+o(1)}+d_*^{o(1)}/P$. This is $O_A(L_j^{-A})$ for
every $A$ by \eqref{size}.

The same cost holds \emph{for each parent} when counting offsets that
lead to obstructed children. Use $d_*$ from level $j+1$ and substitute
$Q_i(p,k)$ for the next parent in the congruence for rule $i'$.
The resulting polynomial in $k$ has leading coefficient
$A'=\kappa_{i'}a_{i'}\ne0$. Modulo the squarefree $d$ there are at most
$(A',d)2^{\omega(d)}$ roots, by allowing all residues at primes dividing
$A'$. Summing $O((P/d+1)(A',d)2^{\omega(d)})$ over $d$ gives the same
fractional bound because $\log X_{j+1}=2L_j+O(1)$.
For the pure square rule $h=p>d_*$, so there are no obstructions.

Remove obstructed primes permanently. Among the others mark the
exceptional primes from \eqref{stepbound}, taking the union over the
rules. The map $p\mapsto a_i p+c_i$ is injective, so at most
$O(P\exp(-cL_j^{1/10}))$ primes are marked. Each unmarked remaining
prime has at least $2B_j$ nonobstructed successors per rule, where
\[
 B_j=\left\lfloor\frac{c_1 P}{L_j\log L_j}\right\rfloor
\]
and $c_1>0$ is sufficiently small. For the corollary count only
successors satisfying the extra conditions. A child has $O(1)$
incoming edges for each rule. In fact $k^2+b_i k$ ranges over an
interval of length $a_i P$ for a fixed child and has successive
spacings $\gg P$. Each such $k$ determines its parent.

Stop at level $J$ and keep every nonobstructed, unmarked prime there.
Proceed backwards, keeping a nonobstructed, unmarked prime precisely when
at least $B_j$ children per rule have been kept. Let $d_j$ count the
discarded \emph{nonobstructed} primes divided by $X_j$. Each newly
discarded unmarked parent lost at least $B_j$ nonobstructed children
for one rule. Counting incidences and using $X_{j+1}=\lambda^2P^2$
gives
\begin{equation}\label{rec}
 d_j\le C\exp(-cL_j^{1/10})+C L_j^2 d_{j+1}
\end{equation}
with the second term absent at $J$. For sufficiently large $X$,
$L_{j+1}\ge1.9L_j$. Hence $d_j\le\exp(-cL_j^{1/10}/2)$ by backward
induction, since
\[
 C L_j^2\exp\big(-\tfrac c2(1.9^{1/10}-1)L_j^{1/10}\big)=o(1).
\]
This is uniform in $J$. At each fixed level the retained sets decrease
as $J$ increases, by monotonicity of the retention rule. They stabilize
because the level is finite. Their intersections retain the same
cardinality bounds and the same branching, by stabilization at the
two adjacent levels. Including the obstructed primes in the exceptional
count proves the assertions.
\end{proof}

\begin{example}[Failure of iteration from logarithmic losses alone]\label{forest}
Set $\lambda=1$ and take $\lfloor X_j/L_j\rfloor$ abstract vertices
at level $j$. Give each that many children, disjoint between parents.
This fits because the occupied fraction of the next level is $O(1/L_j)$.
In the original forest mark every vertex with at least
$m_j=\lfloor\frac12\log_2 L_j\rfloor$ generations of ancestry.
Delete all outgoing edges of marked vertices. If $m_j>j$ there are
none. Otherwise the marked fraction is at most
\[
 \prod_{i=j-m_j}^{j-1}\frac C{L_i}
 \le (C/\sqrt{L_j})^{m_j}\ll_A L_j^{-A}
\]
for every fixed $A$. Yet a path starting on any level $j_0$ must stop,
since eventually $j-j_0\ge m_j$. Thus bounded incoming multiplicity and
the usual logarithmic exceptional estimates alone cannot imply infinite
continuation.
\end{example}

\section{A comparison with the square model}\label{transfer}

Use the notation of Section~\ref{descent}. Fix a nonzero smooth function
$0\le f\le1$ compactly supported in $(0.60,0.74)$, and put
\[
 Y=2\kappa\lambda^2 X^2,\qquad I_f=\int_0^\infty f(x^2)\,dx,\qquad
 F(v)=\frac{f(v/Y)}{2\sqrt v}\quad(v>0)
\]
with $F(v)=0$ for $v\le0$. Thus $\int F=\sqrt Y I_f$. On the support
of $f((2^b k+b)^2/Y)$ with $k\ge1$, the ratio $k/(\lambda X)$ is
between $\sqrt{1.20}+O(X^{-1})$ and $\sqrt{1.48}+O(X^{-1})$.
In particular $k\in\mathcal K(X)$ for large $X$.

Let $\delta$ be positive and at most $1/500$. It will be fixed
sufficiently small at the end. Write
\[
 V=Y^{\delta/4},\quad Z=Y^{1/4-\delta},\quad U=Y^{1/2-\delta},
 \quad \eta=\delta/10,\quad R=Y^{\eta/100}.
\]
For integers $q\ge1$ let $P^-(q)$ be the least prime factor, with
$P^-(1)=\infty$, and let
\begin{equation}\label{weight}
 w(q)=\ind_{2\nmid q}\ind_{P^-(q)\ge Z}
       \left(1-\sum_{\substack{Z\le\ell\le U\\ \ell\mid q}}1\right).
\end{equation}
Here and below all implicit constants in the comparison may depend on
fixed $\delta$. On the relevant range $q\asymp Y$ there are at most
four prime factors with multiplicity when $w(q)\ne0$. The weight is $1$
on primes. A composite has nonpositive weight unless it is the product
of two primes both exceeding $U$, since $U^3>q$. We will subtract these
products on the original sequence in Section~\ref{endpoint}.

For integers $v$ define
\[
 \begin{gathered}
 K_r(v)=\frac1r\sum_{u\bmod r}^{*}\sum_{x\bmod r}
          \ex_r(u(x^2-v)),\\[3pt]
 \sigma_0(v)=F(v)\sum_{r\le R}K_r(v),\qquad
 \sigma_1(v)=f(v/Y)\ind_{\{v\text{ a positive square}\}} .
 \end{gathered}
\]
A star restricts the sum to units. By additive orthogonality,
$\sum_{r\mid m}K_r(v)=\#\{x\bmod m:x^2\equiv v\bmod m\}$. Thus $K_r$
is multiplicative in $r$ by inversion, $K_1=1$, $K_2=0$ and
$K_\ell(v)=\jac v\ell$ for odd $\ell$. For $(u,r)=1$ the inner Gauss
sum has modulus at most $\sqrt{2r}$, by squaring and summing first over
one variable with the difference fixed. Only differences $z$ with
$r\mid2z$ survive. Consequently $|K_r(v)|\le\sqrt{2r}$ and the sum
of squares of its Fourier coefficients is at most $2$.

\subsection*{The bilinear input}
We use \cite[Definition 1 and Proposition 2.4]{GMPP}, with $Y$ as the
global parameter. For coefficients $|\gamma_h|\le1$ on $1\le h\le H$ put
\[
 W_n=\sum_{h\le H}\gamma_h(\sigma_1(n-h)-\sigma_0(n-h)).
\]
For $H=Y^{1/2-\nu}\le Y^{1/2+o(1)}$, $\nu\le1/6-2\eta$, and $M,N>1$
with $MN=Y$ and $Y^{\nu+\eta}<N<Y^{1/4-\nu/2-\eta}$, the cited
estimate gives
\begin{equation}\label{bilinear}
 \left|\sum_{m\sim M}\sum_n \alpha_m\beta_n W_{mn}\right|
 \le Y^{o(1)} H\sqrt Y R^{-1/4}
\end{equation}
for divisor-bounded coefficients with $\beta_n$ supported on squarefree
integers. Here $m\sim M$ denotes a dyadic interval. We only use fixed
smooth $f$, and the coefficients below are bounded by fixed powers of
divisor functions. The large coefficient $\alpha_m$ can be supported on
multiples of $4$. This last feature is needed for $b=1$.

\begin{lemma}\label{compare}
Write
\[
 A_h=\sum_{k\ge1}f((2^b k+b)^2/Y) w(Q_t(k)),\qquad
 B_h=\sum_{q\ge1} w(q)\sigma_0(\kappa q-h).
\]
For some $\epsilon=\epsilon(\delta)>0$,
$\sum_t |A_h-B_h|\ll X^{2-\epsilon}$ over the shifts of
Section~\ref{descent}.
\end{lemma}

\begin{proof}
The identity \eqref{defh} gives
$A_h=\sum_q w(q)\sigma_1(\kappa q-h)$, because in the divided case
the square must be odd and its positive root is $2k+1$ on the support.
Choose $H=CX$ covering all $h$, with $C$ fixed. It suffices to bound
$\sum_q w(q)W_{\kappa q}$ uniformly for $\gamma_h$ supported on these
shifts, since one may take the conjugate phase of each discrepancy.

Expand roughness on odd $q$ as a sum of $\mu(d)$ over odd squarefree
$d\mid q$ having all prime factors below $Z$. Each summand may also have
one marked prime $\ell\in[Z,U]$ dividing $q$. Such a prime is coprime
to $d$.

\emph{Divisors $d\le V$.} The prescribed odd modulus $m=d$ or $d\ell$
is squarefree and at most $M_0=VU=Y^{1/2-3\delta/4}$, with
multiplicity at most $1+\omega(m)$. For each $h$, the actual count at
odd multiples of $m$ is
\begin{equation}\label{actual}
 \frac{\sqrt Y I_f}{2m}\sum_{s\mid m}K_s(-h)+O_f(2^{\omega(m)}).
\end{equation}
In fact each root class of $-h\bmod m$ has one allowed parity for the
positive root. In the divided case it is odd and $h\equiv3\bmod8$,
so the quotient by $4$ is odd. Summation of the smooth weight in
each progression gives \eqref{actual} with bounded error per class.

In the model write $q=m(2a+1)$. Averaging $K_r(\kappa q-h)$ over
$a\bmod r$ kills all terms unless $r\mid 2\kappa m$, since its
additive frequencies are primitive. For $r=2^i s$ with $s\mid m$ the
surviving value is $c_i K_s(-h)$, where the lists from $i=0$ are
\[
 (c_0,c_1)=(1,0)\quad(b=0),\qquad
 (c_0,c_1,c_2,c_3)=(1,0,1,2)\quad(b=1).
\]
For the second list use the root counts at $1\bmod8$ for the moduli
$1,2,4,8$. The model main term is therefore
\[
 \frac{\sqrt Y I_f}{2\kappa m}\sum_i c_i
       \sum_{\substack{s\mid m\\2^i s\le R}}K_s(-h).
\]
The nonzero Poisson frequencies are negligible to any fixed power of
$Y$, even after all summations. Indeed the step in the smooth variable
on splitting into residue classes is at most $2\kappa mR$, a fixed
power smaller than $Y$, and the Fourier transform of $F$ is
$O_{f,J}(\sqrt Y(1+Y|\xi|)^{-J})$ at frequency $\xi$.

Since $\sum_i c_i=\kappa$, the difference of main terms involves only
$s>R/8$. For $s\asymp S$ Cauchy--Schwarz on the Fourier coefficients
and the additive large sieve \cite[Theorem 1]{Harcos} give
\[
 \sum_{s\asymp S}\left|\sum_h\gamma_h K_s(-h)\right|^2
 \ll (H+S^2)H .
\]
Indeed the distinct reduced frequencies are $\gg S^{-2}$ apart.
Summing reciprocal weights over multiples of $s$ costs $Y^{o(1)}/s$.
Thus the cost on this block is
$\ll \sqrt Y Y^{o(1)}(H/\sqrt S+\sqrt{HS})$.
This saves a power compared with $H\sqrt Y$ throughout
$R/8<S\ll M_0$, as does the rounding cost $HM_0 Y^{o(1)}$.

\emph{Divisors $d>V$.} Order the prime factors of $d$ increasingly and
take the shortest initial product $u>V$. Write $d=ud'$. With $P^+(u)$
denoting its largest prime factor, this amounts to
\[
 V<u\le VZ,\qquad u/P^+(u)\le V,\qquad P^+(u)<P^-(d').
\]
The last inequality enforces disjointness and uniqueness of the split.
Put $m=\kappa q/u$. Conditions on $m$ include $\kappa\mid m$,
$m/\kappa$ odd and $d'\mid m/\kappa$. In a marked term also impose
$\ell\mid m/\kappa$. The marked prime cannot divide $ud'$.
All restrictions apart from the displayed strict comparison now belong
to one of $u$ and $m$. To separate that comparison, set
$P^-(1)=\lfloor Y\rfloor+1$ temporarily and expand the indicator of a
positive difference $P^-(d')-P^+(u)$ on the cyclic group of order
$\lceil5Y\rceil$, using residues between $1$ and half the order.
The differences lie strictly within half the order. The normalized
Fourier coefficients have absolute sum $O(\log Y)$ by the geometric
sum formula. Each resulting summand has a squarefree coefficient on
$u$, and a coefficient on $m$ bounded by a fixed power of $\tau(m)$
after summing the allowed labels $d',\ell$.

Split $m$ dyadically. By support $N=Y/M\asymp u$, and
$\nu=O(1/\log Y)$. The interval of exponents
$[\delta/4,1/4-3\delta/4]$ for $u$ lies inside the range of
\eqref{bilinear}, with margins $3\delta/20+o(1)$ and
$13\delta/20+o(1)$. The saving $R^{-1/4}=Y^{-\delta/4000}$ absorbs
the Fourier and dyadic costs. This proves the lemma.
\end{proof}

\section{The model and its exceptional character}\label{model}

\subsection{Discarding large denominators}
We replace $F(\kappa q-h)$ in $B_h$ by $F_0(q)=F(\kappa q)$.
This costs $O(R^{3/2})$ for each shift since
$\|F'\|_\infty\ll Y^{-3/2}$, $h\ll\sqrt Y$ and $w$ is bounded on
the union of the supports. Put $a_q=w(q)F_0(q)$. We have
$\sum_q|a_q|^2\ll1$. The terms $D<r\le R$ after this replacement
contribute in absolute first moment over shifts
\begin{equation}\label{tail}
 \sum_t\left|\sum_{D<r\le R}\sum_q a_q K_r(\kappa q-h)\right|
 \ll X^2 D^{-1/2}.
\end{equation}
In fact take arbitrary phases $\gamma_h$ as above and use
Cauchy--Schwarz on the primitive frequencies in a block $r\asymp S$.
The Gauss bound and two applications of the additive large sieve give
\[
 \ll S^{-1/2}((H+S^2)H)^{1/2}
       \left((Y+S^2)\sum_q |a_q|^2\right)^{1/2}.
\]
Multiplication by $\kappa$ leaves at most $\kappa$ repetitions of
any frequency, and the resulting reduced denominators are $O(S)$.
Summing the geometric bound gives \eqref{tail} since $R^2=o(H)$.
There is no factor $Y^{o(1)}$ in this estimate.

Together with Lemma~\ref{compare} this yields
\begin{equation}\label{low}
 A_h=\sum_{r\le D}\sum_q w(q)F_0(q)K_r(\kappa q-h)+O(X/L^4)
\end{equation}
except on $O(X^{1-\epsilon}L^4+XL^4e^{-20T})$ shifts, by Markov's
inequality. This is $O(Xe^{-T})$ for sufficiently large $X$.

\subsection{One exceptional conductor at the whole scale}
\begin{lemma}\label{progression}
There is at most one primitive real nonprincipal character $\chi_*$
of conductor $r_*\le D$ whose induced characters need to be excepted
from the following bound. For all remaining Dirichlet characters
$\chi\bmod r$ with $r\le D$, uniformly for $Y^{1/5}\le v\le 2Y$,
\begin{equation}\label{primes}
 \sum_{\ell\le v}\chi(\ell)
   =\ind_{\chi\ {\rm principal}}\Li(v)+O(v e^{-c_0\sqrt L})
\end{equation}
for an absolute $c_0>0$, where $\Li(v)=\int_2^v dx/\log x$.
The odd part $d_*$ of the exceptional conductor, if present, is
squarefree, satisfies \eqref{size}, and $r_*/d_*\le8$.
\end{lemma}

\begin{proof}
Apply the Landau--Page theorem \cite[Lemma 7.1]{FGKMT} with
$Q=\exp(\sqrt L)$, larger than $D$ for all sufficiently large $X$.
At heights $\le Q$ it gives a zero-free strip
$\Re s>1-c_2/\sqrt L$ for a sufficiently small absolute $c_2>0$,
except possibly for a real zero of a single primitive quadratic
character. Only designate this character if its conductor is at most
$D$ and it has such a zero. The choice uses $X$ alone. A primitive
quadratic character has squarefree odd conductor part and $2$-part at
most $8$, by the classification of quadratic characters. For its real
zero $\beta_*$, Siegel's theorem \cite[Theorem 11.3]{Kedlaya} gives
\[
 r_*^{-\varepsilon}\ll_\varepsilon 1-\beta_*<c_2/\sqrt L.
\]
Taking $\varepsilon$ arbitrarily small gives \eqref{size}.

For the other primitive nonprincipal characters the functional equation
also excludes nontrivial zeros with $\Re s<c_2/\sqrt L$ up to the same
height. The uniform truncated explicit formula
\cite[Chapters 10--11, especially \S11.1]{Kedlaya} at height $Q$ gives,
for integral $Y^{1/10}\le x\le2Y$,
\[
 \sum_{n\le x}\Lambda(n)\chi(n)
  =-\sum_{|\Im\rho|<Q}\frac{x^\rho}{\rho}
    +O\left(\sum_{|\Im\rho|<1}|\rho|^{-1}
            +xQ^{-1}\log^2(rx)\right),
\]
where $\Lambda$ is the von Mangoldt function and $\rho$ ranges over
nontrivial zeros. The zero count in a unit height interval at
height $u$ is $O(\log(r(2+|u|)))$. With the reflected strip this gives
$\sum_{|\Im\rho|<Q}|\rho|^{-1}\ll L^{O(1)}$. Since
$\log x\gg L$, the bound is $O(xe^{-c_3\sqrt L})$ for some $c_3>0$.
Remove higher prime powers, discard terms below $\sqrt v$ trivially and
use partial summation on $[\sqrt v,v]$. The principal character case
follows from the classical prime number theorem
\cite[Theorem 8.7]{Kedlaya}. Inducing a character changes the unweighted prime sum at
only $O(\log(2r))$ primes. This proves \eqref{primes}.
\end{proof}

\subsection{Fourier coefficients on the unit group}
For $r\le D$ and $\chi\bmod r$ write
\[
 C_r(\chi,h)=\frac1{\vphi(r)}
   \sum_{z\bmod r}^{*} K_r(\kappa z-h)\overline{\chi(z)},\qquad
 C_r(h)=C_r(\chi_0,h),
\]
with $\chi_0$ principal modulo $r$. These coefficients factor over prime
powers by the Chinese remainder theorem. For an odd prime,
\begin{equation}\label{means}
 C_\ell(h)=-\frac{\jac{-h}\ell}{\ell-1},\qquad
 C_{\ell^j}(h)=0\quad(j\ge2).
\end{equation}
The first identity removes the term $z=0$ from a complete character sum.
For the second, changing the last digit of $z$ kills each primitive
additive frequency. At $2$ the means for $2^i$, starting with $i=0$,
are the same $c_i$ as in the small divisor calculation, continued by
zeros. For $b=0$ the averaged root count at every positive power of $2$
is one, since exactly half the residues $x$ have $x^2+h$ odd. For
$b=1$ the target $4z-h$ is $1\bmod8$. Every such target has four
square roots modulo $2^i$ for $i\ge3$. Indeed, at each lift the roots
modulo $2^i$ pair by translation by $2^{i-1}$, which changes their
squares by $2^i\bmod 2^{i+1}$, and each successful root lifts twice.
Taking successive differences of root counts proves the assertion.

If $\chi$ is induced by $\chi_*$, each odd $\ell\mid d_*$ gives
the twisted factor
\begin{equation}\label{twists}
 \frac1{\ell-1}\sum_{z\bmod\ell}
  \jac{z(\kappa z-h)}{\ell}
  =
  \begin{cases}
   1,&\ell\mid h,\\
   -1/(\ell-1),&\ell\nmid h .
  \end{cases}
\end{equation}
Here $\kappa$ is a square unit. In the second case completing the square
gives the sum of $\jac{x^2-c}{\ell}$ for $c\ne0$, equal to $-1$ since
$(x-y)(x+y)=c$ has $\ell-1$ solutions. Higher exponents again vanish
by varying the last digit. At $2$, for $b=1$ the kernel is constant
on odd $z$ and hence every nonprincipal local twist has zero mean.
For $b=0$ varying the last digit kills the twist at exponents above $3$.
The remaining factors at $2$ are bounded absolutely.

There is at most one induced copy $\chi_{*,r}$ at each modulus.
With $d'=d_* /(d_*,h)$, the preceding calculation gives
\begin{equation}\label{exc}
 \sum_{\substack{r\le D\\ r_*\mid r}}
    |C_r(\chi_{*,r},h)|
 \ll \frac1{\vphi(d')}
       \prod_{2<\ell\le D}\left(1+\frac1{\ell-1}\right)
 \ll \frac{\log D}{\vphi(d')}.
\end{equation}
Outside \eqref{obstruction}, $d'\ge\sqrt{d_*}$. By \eqref{size}
and $\vphi(n)\gg_\varepsilon n^{1-\varepsilon}$ this is
$O_A(L^{-A})$ for every fixed $A$. The factor $1/\vphi(d')$ can
disappear entirely when $d_*\mid h$, which motivates the congruence
removal in Section~\ref{descent}.

\subsection{Finite products and the size of the local factor}

\begin{lemma}\label{product}
Outside $O(Xe^{-cT})$ shifts,
\[
 \sum_{r\le D} C_r(h)=\kappa\,2^{-b}\Sf(h)+O(L^{-4}),
 \qquad
 (\log L)^{-1}\ll\Sf(h)\ll\log L .
\]
\end{lemma}

\begin{proof}
All averages $\E$ in this proof are over the allowed $t$ at the given
scale. The step of $h$ along this progression is either $1$ or $8$,
invertible modulo every odd integer. For distinct odd squarefree $d,e$
the product $\jac{-h}d\jac{-h}e$ has complete mean zero modulo
$\lcm(d,e)$, by the prime dividing just one of $d,e$. The incomplete
period contributes $O(\lcm(d,e)/X)$ to its mean.

Put $B=\exp T$ and
\[
 P(B)=\prod_{2<\ell\le B}\left(1-\frac{\jac{-h}\ell}{\ell-1}\right),
 \qquad
 M(y)=\sum_{\substack{d\le y\\ d\ {\rm odd}}}
       \frac{\mu(d)}{\vphi(d)}\jac{-h}d .
\]
By \eqref{means} the desired sum of coefficients is
$\sum_i c_i M(D/2^i)$. Expand $P(B)$ through degree $m=\lceil T\rceil$.
The absolute tail is at most $\sum_{j>m}(C\log T)^j/j!=O(e^{-T})$
by Mertens' estimates. All retained indices are at most
$B^m=\exp(O(T^2))$. Every odd squarefree index through $B$ occurs with
the same coefficient in this expansion and in each $M(D/2^i)$ with
$c_i\ne0$, since $3^m>B$ and $D/8>B$. The diagonal terms of the
mean square difference thus cost
$\ll\sum_{d>B}\vphi(d)^{-2}\ll B^{-1+o(1)}$. All other terms together
cost $X^{-1+o(1)}$, since there are only $\exp(O(T^2))$ pairs and
each period is at most $\exp(O(T^2))$. Hence
\begin{equation}\label{productmean}
 \E |M(D/2^i)-P(B)|^2\ll B^{-1+o(1)}+X^{-1+o(1)} .
\end{equation}

For $B<\ell<X^{1/8}$ the logarithm of the remaining product equals
$-\sum_\ell \jac{-h}\ell/(\ell-1)+O(1/B)$. The mean square of this sum
is $\ll 1/B+X^{-3/4}$, since each distinct pair costs $O(1/X)$ after
including the reciprocal weights. Apply Chebyshev's inequality here
and in \eqref{productmean} at threshold $L^{-6}$. Using $P(B)\ll L$
and $\sum c_i=\kappa$ gives the first assertion with
$O(Xe^{-T/2})$ exceptions for large $X$.

For the second assertion put
$Z_h=\sum_{L<\ell\le B}\jac{-h}{\ell}/(\ell-1)$.
In its $2m$-th moment a product of primes which is not a square has
complete mean zero, again by a prime of odd multiplicity. The total
cost of incomplete periods is
$\ll B^{2m}(C\log T)^{2m}/X=X^{-1+o(1)}$.
A square product permits a pairing of its positions into equal primes.
Summing over all pairings overcounts nonnegative terms, whence
\[
 \E |Z_h|^{2m}
 \le (2m-1)!!\left(\sum_{\ell>L}\frac1{(\ell-1)^2}\right)^m
       +O(X^{-1+o(1)})
 \le (Cm/L)^m+O(X^{-1+o(1)}).
\]
Thus $|Z_h|\le1$ except on $O(Xe^{-T})$ shifts. The log product over
this range differs from $-Z_h$ by $O(1/L)$. The product beyond $B$
was already controlled. Mertens' bounds for the primes through $L$
now give both bounds on $\Sf(h)$.
\end{proof}

\subsection{The signed mass}
Write $z=1/4-\delta$ and $u=1/2-\delta$. For $1\le j\le4$ let
\[
 \Delta_j(z)=\{(s_1,\ldots,s_j):s_i\ge z,\ \textstyle\sum_i s_i=1\},
 \qquad W_j(s)=1-\sum_{i=1}^j\ind_{s_i\le u}.
\]
Measure this simplex in the first $j-1$ coordinates with
$s_j=1-\sum_{i<j}s_i$. The singleton for $j=1$ has mass one. Define
\begin{equation}\label{mass}
 \mathcal M_\delta=\sum_{j=1}^4\frac1{j!}
  \int_{\Delta_j(z)} \frac{W_j(s)}{s_1\cdots s_j}\,
               ds_1\cdots ds_{j-1}.
\end{equation}

\begin{lemma}\label{masslemma}
Uniformly outside \eqref{obstruction} and $O(Xe^{-cT})$ more shifts,
\begin{equation}\label{Aestimate}
 A_h=(\mathcal M_\delta+o(1))
       \frac{\sqrt Y I_f}{2^b\log Y}\Sf(h)+O(X/L^4).
\end{equation}
For $0<\delta\le1/500$ one has $\mathcal M_\delta>0.64$.
\end{lemma}

\begin{proof}
Expand the right side of \eqref{low} in ordered products
$q=p_1\cdots p_j$ of primes $p_i\ge Z$, with weight
$(1-\sum_i\ind_{p_i\le U})/j!$. This is exact for squarefree $q$.
On products with repetitions both the original and expanded coefficients
are bounded, and there are $O(\sum_{p\ge Z}Y/p^2)=O(Y/Z)$ such $q$.
Their total contribution to the discrepancy is $O(XR^{3/2}/Z)$ per
shift by the absolute kernel bound. This is $o(X/L^4)$.

Fix the first $j-1$ primes with product $v_0$ (empty product $1$).
Every prime label exceeds $D$. As a function of the last prime $p$,
the kernel expands as
\[
 K_r(\kappa v_0p-h)
   =\sum_{\chi\bmod r} C_r(\chi,h)\chi(v_0)\chi(p).
\]
For $p\ge Z$ split the test at $U$. The supremum plus total variation
of $F_0(v_0p)$ is $O(Y^{-1/2})$, and $p\asymp Y/v_0$ on its support.
For each nonexceptional character Lemma~\ref{progression} and partial
summation cost $O(Xe^{-c_0\sqrt L}/v_0)$ before its coefficient,
and give the density $dx/\log x$ only for the principal character.
The relevant endpoints lie between $Y^{1/5}$ and $2Y$.
Summing the errors costs $O(XD^{5/2}e^{-c_0\sqrt L})$, because
$|C_r(\chi,h)|\le\sqrt{2r}$ and
$\sum_{Z\le p\le2Y}1/p\ll1$. For the exceptional character the
unsigned prime count bounds the last sum by $O(X/(L v_0))$ before
its coefficient. Equation~\eqref{exc} thus bounds its total by
$O(X/L^4)$ outside \eqref{obstruction}.

The principal expression is the \emph{same} for every $r$, apart from
$C_r(h)$. We evaluate this common expression before multiplying by
$\sum_{r\le D}C_r(h)$. With $v=v_0x$ the last integral has measure
$F_0(v)\,dv/(v_0\log(v/v_0))$, subject to the prime-size indicators
and the weight. Put $s_i=\log p_i/\log Y$ for $i<j$ and write
$v=Yw$. On the fixed compact support in $w$,
\[
 \log(v/v_0)/\log Y=1-\sum_{i<j}s_i+O(1/\log Y),
 \qquad
 \int_0^\infty F_0(v)\,dv=\sqrt Y I_f/\kappa.
\]
On the admitted range the last logarithmic size is at least $z$.
The other labels carry the reciprocal prime measures
$\sum_{Z\le p\le 2Y}p^{-1}\delta_{\log p/\log Y}$, converging weakly
to $ds/s$ on $[z,1]$ by partial summation of the prime number theorem.
Here $\delta_y$ denotes a point mass. The resulting product measures
converge on boxes and hence on bounded regions with null boundary by
upper and lower box approximation. For $j\ge2$ the cuts at $z$ and
$u$ and their $O(1/\log Y)$ perturbations have limiting boundary
measure zero. For $j=1$ the weight is identically one on the support.
The common expression is therefore
\[
 \frac{\sqrt Y I_f}{\kappa\log Y}\big(\mathcal M_\delta+o(1)\big).
\]
Multiplying by Lemma~\ref{product} proves \eqref{Aestimate}. This
order of summation avoids multiplying a relative $o(1)$ by a sum of
absolute local coefficients.

The prime contributes $1$ and $W_2\ge0$ since $2u<1$. For $j=3,4$
we have $W_j\ge1-j$. Put $a=1/4-1/500=31/125$. The simplex
$\Delta_j(a)$ in our coordinates has volume
$(1-ja)^{j-1}/(j-1)!$ by translation and scaling. On $\Delta_3(a)$
the product is at least $a^2(1-2a)$ by concavity of the log product
and evaluation at the vertices. On $\Delta_4(a)$ use the lower bound
$a^4$. We obtain the exact lower estimate
\[
 \mathcal M_\delta\ge
 1-\frac{2(1-3a)^2}{12a^2(1-2a)}
   -\frac{3(1-4a)^3}{144a^4}
 =\frac{1808655629}{2792727504}>\frac{16}{25}.
 \qedhere
\]
\end{proof}

\section{Products of two large primes at fixed determinant}\label{endpoint}

We prove the estimate needed to turn the signed mass into a lower bound
for primes. Its uniformity in $h$ lets us apply it even to a thin set of
parent primes.

\begin{proposition}\label{determinant}
Let $h$ be as in \eqref{defh}, and let $X^{0.99}\ll M\ll X$. The
number of triples $(r,d,p')$ with
\[
 |r|\ll X,\quad M\le d<2M,\quad d,p'\in\PP,\quad
 p'\ge X^{0.99},\qquad r^2+h=d\kappa p'
\]
is $\ll X\Sf(h)/L^2$. Constants depend only on the fixed comparison
constants in these ranges and in $h\asymp X$.
\end{proposition}

\subsection{Two elementary reductions for the sieve}
We record a form of the Selberg upper sieve, including its short proof
for finite families of local tests, following \cite[\S2]{HB}.

\begin{lemma}\label{sieve}
Let $\mathcal L$ be a finite set of primes. For every squarefree $j<J^2$
supported on $\mathcal L$, suppose the number of points of a finite
family failing the tests at all $\ell\mid j$ is $Ng(j)+R_j$,
where $N\ge0$, $g$ is multiplicative, $g(1)=1$ and $0\le g(\ell)<1$. If
$\sum_{\ell\in\mathcal L}g(\ell)\log\ell\le\frac12\log J$, $J>1$,
then the number passing every test is at most
\[
 2N\prod_{\ell\in\mathcal L}(1-g(\ell))+
 \sum_{j<J^2}3^{\omega(j)}|R_j|
\]
where the last sum has the same support.
\end{lemma}

\begin{proof}
Omit primes with $g(\ell)=0$, which only enlarges the sifted set.
All indices in this proof are squarefree on the remaining primes.
Let $a(\ell)=g(\ell)/(1-g(\ell))$, extended multiplicatively, and
$G=\sum_{e<J}a(e)$. For each point let $n$ be the product of its
failing primes. Majorize the indicator of passing by
$(\sum_{d\mid n,\ d<J}\lambda_d)^2$ with $\lambda_1=1$.
The main quadratic form divided by $N$ equals
\[
 \sum_{d,f<J}\lambda_d\lambda_f g(\lcm(d,f))
 =\sum_{e<J}\frac1{a(e)}
       \left(\sum_{\substack{d<J\\e\mid d}}\lambda_d g(d)\right)^2 ,
\]
since $\sum_{e\mid k}1/a(e)=1/g(k)$. Prescribe the inner sum as
$\mu(e)a(e)/G$. Inversion gives
\[
 \lambda_d=\frac{\mu(d)}G
    \prod_{\ell\mid d}(1-g(\ell))^{-1}
    \sum_{\substack{v<J/d\\(v,d)=1}}a(v).
\]
Thus $\lambda_1=1$, and $|\lambda_d|\le1$ by including in $G$ each
$v$ times each divisor of $d$. The main term is $N/G$, and each
remainder at $j$ occurs at most $3^{\omega(j)}$ times. Finally,
$G\prod_\ell(1-g(\ell))$ is the probability that a product of primes
chosen independently with probabilities $g(\ell)$ is $<J$.
Markov's inequality for its logarithm gives probability at least
$1/2$, as claimed.
\end{proof}

\begin{lemma}[Inverse pairs in a rectangle]\label{inverse}
Let $S\ge2$, $(j,S)=1$ and let two intervals have lengths
$U_1,U_2\ge S$. The number of integer pairs $x,y$ in this rectangle
with $xy\equiv1\bmod S$ in any prescribed pair of classes modulo $j$
is
\[
 \frac{U_1U_2\vphi(S)}{j^2 S^2}
    +O\left(\frac{U_1U_2}{S}S^{-1/2+o(1)}\right).
\]
\end{lemma}

\begin{proof}
Expand both progression counts into additive characters modulo $S$.
The complete sums, divided by $S^2$ in the inversion, are Kloosterman
sums. We use Weil's bound in the form \cite[(3.2)]{AK}
\[
 \left|\sum_{z\bmod S}^{*}\ex_S(mz+n\bar z)\right|
 \le\tau(S) S^{1/2}(m,n,S)^{1/2},
\]
where $\bar z$ is the inverse of $z$. The zero pair gives the main
term with rounding error $O((1+U_1+U_2)/S)$. For $e\mid S$, summing
the absolute value of a progression transform over nonzero frequencies
$m$ divisible by $e$ costs $\ll(S/e)\log(2S)$ by the geometric series
bound, since $m\mapsto jm$ permutes these frequencies. At zero use
$O(U_i)$. Majorize $(m,n,S)^{1/2}$ by
$\sum_{e\mid(m,n,S)}\sqrt e$. After division by $S^2$ the two
nonzero frequencies cost $O(S^{1/2+o(1)})$, and the terms with
one zero cost $O((U_1+U_2)S^{-1/2+o(1)})$. Both fit the claimed bound.
\end{proof}

\subsection{A weighted count of primitive forms}
For $h\asymp X$ let $\mathcal A(h)$ consist of integral matrices
\[
 A=\begin{pmatrix}a&b'\\b'&c'\end{pmatrix},\qquad
 ac'-b'^2=h,\quad 0<a\le c',\quad |2b'|\le a,\quad (a,2b',c')=1 .
\]
In particular $a\le2\sqrt{h/3}$. For odd $\ell$ set
\[
 e(\ell)=1+\jac{-h}\ell,\quad
 e_A(\ell)=\#\{v\bmod\ell: av^2+2b'v+c'\equiv0\bmod\ell\}.
\]

\begin{lemma}\label{forms}
Uniformly in $h$, there are $O(B\log(2B))$ members of $\mathcal A(h)$
with $a\le B$ for $B\ge1$. For $v=X^{1/10000}$,
\begin{equation}\label{formproduct}
 \sum_{A\in\mathcal A(h)}
    \prod_{2<\ell<v}(1-e_A(\ell)/\ell)\ll\sqrt X/L.
\end{equation}
\end{lemma}

\begin{proof}
For every form one has $e_A(\ell)=e(\ell)-\ind_{\ell\mid a}$.
For $\ell\nmid a$ complete the square. For $\ell\mid a$,
$b'^2\equiv-h\bmod\ell$, so if $\ell\nmid h$ the equation is linear
and $e(\ell)=2$. If $\ell\mid h$ the polynomial is a nonzero constant
by primitivity and $e(\ell)=1$.

Let $R^*(a)$ count residues $b'\bmod a$ with $a\mid b'^2+h$ and
$(a,2b',(b'^2+h)/a)=1$. At $\ell^j\Vert a$ the additional test when
$\ell\mid2b'$ is $\ell^{j+1}\nmid b'^2+h$, independent of the lift
of $b'$ modulo $\ell^j$. The Chinese remainder theorem gives
multiplicativity. There are at most $2R^*(a)$ forms at $a$, including
the possibility of both endpoints for $b'$. Define
\[
 f_h(a)=R^*(a)
   \prod_{\substack{\ell\mid a,\ \ell>2\\e(\ell)>0}}
        \frac{\ell-e(\ell)+1}{\ell-e(\ell)} .
\]
For a form this correction restores the missing root at each odd
prime dividing $a$. Extending it to primes $\ge v$ can only increase
the upper bound. Thus the sum in \eqref{formproduct} is at most
\begin{equation}\label{restore}
 2\prod_{2<\ell<v}(1-e(\ell)/\ell)\sum_{a\le 2\sqrt h} f_h(a).
\end{equation}

The complete local sums satisfy
\begin{equation}\label{euler}
 1+\sum_{j\ge1}\frac{f_h(\ell^j)}{\ell^j}
 =\begin{cases}
  (1-e(\ell)/\ell)^{-1},&\ell>2,\\
  3/2,&\ell=2.
 \end{cases}
\end{equation}
For $\ell\nmid2h$ each simple root lifts uniquely, so
$R^*(\ell^j)=e(\ell)$ for all $j\ge1$. For $\ell\mid 2h$ write $s_j$
for the unrestricted number of square roots of $-h\bmod\ell^j$.
Here every root has $\ell\mid2b'$, and a nonprimitive root has
all $\ell$ lifts. Hence $R^*(\ell^j)=s_j-s_{j+1}/\ell$.
We have $s_j\le4\ell^{\lfloor j/2\rfloor}$. If $\ell^j\mid h$ count
the roots of zero. Otherwise a root requires
$\operatorname{ord}_\ell h=2w<j$ and dividing by $\ell^{2w}$ gives
at most four unit roots, each with $\ell^w$ lifts. Telescoping now gives
$\sum_{j\ge1}R^*(\ell^j)/\ell^j=s_1/\ell=1/\ell$.
Including the correction proves \eqref{euler}, also for determinants
divisible by arbitrarily high prime powers.

We give the mean value bound needed for cancellation in \eqref{restore}.
Uniformly for $y\ge2$,
$\sum_{\ell^j\le y} f_h(\ell^j)\log(\ell^j)\ll y$.
For the first two powers use $f_h(\ell)\ll1$, $f_h(\ell^2)\ll\ell$
and Chebyshev's prime bound. For $j\ge3$ the root estimate gives a total
$O(y^{5/6}\log^2(2y))$ since each term is $O(\sqrt y\log y)$ and
$\ell\le y^{1/3}$. Expand $\log a$ as a sum over exact prime powers
and drop coprimality of the complementary factor to obtain
\[
 \sum_{a\le B}f_h(a)\log a
 \le\sum_{m\le B}f_h(m)\sum_{\ell^j\le B/m} f_h(\ell^j)\log(\ell^j)
 \ll B\sum_{m\le B} f_h(m)/m.
\]
Bound $a\le\sqrt B$ separately by $\sqrt B\sum_{a\le B} f_h(a)/a$.
For $B\ge3$ this proves
\[
 \sum_{a\le B}f_h(a)\ll\frac{B}{\log B}
            \prod_{2<\ell\le B}(1-e(\ell)/\ell)^{-1}
\]
by \eqref{euler}. The product is $O(\log^2 B)$ by Mertens' estimates.
This gives the first claim, with bounded $B$ handled directly.
In \eqref{restore} take $B=2\sqrt h$. The factors below $v$ cancel and
the remaining product is bounded since $\log B/\log v$ is bounded.
This gives \eqref{formproduct}.
\end{proof}

\subsection{Reduction and local sieving}

\begin{proof}[Proof of Proposition~\ref{determinant}]
The $O(1)$ possible primes $d\mid h$ force $d\mid r$ and cost
$O(X/M+1)$ altogether. Otherwise $(d,2r)=1$. The positive definite
integral form with matrix
$\left(\begin{smallmatrix}d&r\\r&\kappa p'\end{smallmatrix}\right)$
is primitive and has determinant $h$. It can be written
\begin{equation}\label{basis}
 \begin{pmatrix}d&r\\r&\kappa p'\end{pmatrix}
 =G^{\mathsf T}AG,\qquad A\in\mathcal A(h),\quad
 G=\begin{pmatrix}x&w\\s&y\end{pmatrix}\in{\rm SL}_2(\ZZ).
\end{equation}
Indeed choose a shortest nonzero vector for the form, necessarily
primitive, extend to an oriented integral basis and reduce the cross
term by adding a multiple of the first vector to the second. The
inverse basis change gives $G$. This preserves the content of the
form, since both changes have integer entries. Counting all possible
reduced forms and changes of basis gives an upper bound.

For a fixed $A$ put
\[
 P=\sqrt{M/a},\qquad Q=\sqrt{Ma/h},\qquad t_0=\max(1,X/M).
\]
Then $Q\ll P$ and $t_0PQ\asymp\sqrt X$. From
$ad=(ax+b's)^2+hs^2$ we have $|s|\ll Q$, $|ax+b's|\ll\sqrt{aM}$.
If $s=0$ then $x=\pm1$ and $d=a\ll\sqrt X$, impossible.
The identity
\begin{equation}\label{identity}
 sr=dy-(ax+b's)
\end{equation}
follows from $xy-sw=1$. It gives $|y|\ll t_0|s|+1/P\ll t_0|s|$.
Use an enclosing rectangle in $x,y$ of lengths $U_1\asymp P$,
$U_2\asymp t_0|s|$, enlarged to at least $|s|$ in each direction.
Here $x$ lies in an interval about $-b's/a$ by the bound on $ax+b's$.
The congruence $xy\equiv1\bmod |s|$ determines $w=(xy-1)/s$.
Counting one residue class of $y$ per admissible $x$ gives
$O(t_0P)$ pairs per $s$ and $O(\sqrt X)$ per form.

Lemma~\ref{forms} bounds the contribution of $a<X^{0.4}$ by
$O(X^{0.9}L)$. For the other forms $Q\gg X^{0.195}$. Hence
$1\le|s|<X^{0.1}$ costs $O(X^{0.1}t_0P)\ll X^{0.405}$
per form, or $O(X^{0.905}L)$ in total.

For the remaining rectangles put $S=|s|\ge X^{0.1}$, $v=X^{1/10000}$.
Sieve the two diagonal entries of $G^{\mathsf T}AG$ by primes
$2<\ell<v$ with $\ell\nmid s$. Each desired pair passes, because the
diagonals in \eqref{basis} are a large prime and $\kappa$ times a large
prime. Over all pairs of residue classes modulo such an $\ell$, the
fraction passing is exactly
\begin{equation}\label{localtest}
 1-g(\ell)=(1-e_A(\ell)/\ell)(1-e(\ell)/\ell).
\end{equation}
In fact the first entry $ax^2+2b'xs+c's^2$ excludes $e_A(\ell)$
values of $x$. For each remaining $x$, \eqref{identity} makes the
off-diagonal entry $r$ uniform as $y$ varies. The second entry vanishes
precisely when $r^2+h$ does, by the determinant identity. Thus
$g(\ell)\le4/\ell$ and $g(\ell)<1$, even at $\ell=3$.

By the Chinese remainder theorem and Lemma~\ref{inverse}, the failed
counts in Lemma~\ref{sieve} have
\[
 N=\frac{U_1U_2\vphi(S)}{S^2}\ll t_0P,\qquad
 R_j\ll j^2 t_0P\, S^{-1/2+o(1)} .
\]
Take $J=X^{1/400}$. We have
$\sum g(\ell)\log\ell\le4\log v+O(1)<\tfrac12\log J$.
The sieve remainder is
$\ll t_0P X^{3/200+o(1)}S^{-1/2+o(1)}
 \ll t_0P X^{-0.035+o(1)}$ per $s$.
Restoring omitted factors at the odd primes dividing $s$ in
\eqref{localtest} costs at most
$\prod_{\ell\mid S}(1+C/\ell)$ for an absolute $C$, since both root
counts are at most $2$. This multiplier has bounded mean over
$S\le y$ by expansion and convergence of $\prod_\ell(1+C/\ell^2)$.

Sum over both signs of $s$, using $t_0PQ\asymp\sqrt X$. The bound per
form is
\[
 \ll \sqrt X\left(X^{-0.035+o(1)}
  +\prod_{2<\ell<v}(1-e_A(\ell)/\ell)
   \prod_{2<\ell<v}(1-e(\ell)/\ell)\right).
\]
For any fixed $\xi>0$,
\begin{equation}\label{singleproduct}
 \prod_{2<\ell<X^\xi}(1-e(\ell)/\ell)\ll_\xi \Sf(h)/L.
\end{equation}
Indeed extract $1-1/\ell$ and compare the remaining product with
\eqref{singular}. Changing between two fixed positive powers of $X$
costs a bounded factor by Mertens' estimates. Now apply
\eqref{formproduct} for the other product. The total main contribution
is $\ll X\Sf(h)/L^2$. The errors, including the discarded ranges, are
$O(X^{0.965+o(1)})$ by the form count and are negligible even when
$\Sf(h)\asymp1/L$. This proves the proposition.
\end{proof}

\section{Completion of the one-step bound}\label{finish}

\begin{proof}[Proof of Proposition~\ref{step}]
The semiprimes counted with positive weight in \eqref{weight} have
smaller prime factor $d\in(U,CX]$. For each dyadic range of $d$ use
Proposition~\ref{determinant} with $r=2^b k+b$. The other prime factor
is at least $d$ and $U\gg X^{1-2\delta}\gg X^{0.996}$ uniformly in
$0<\delta\le1/500$, so both size conditions hold for large $X$.
There are $O(1+\delta L)$ ranges, since $Y\asymp X^2$. Their total
cost is
\begin{equation}\label{balanced}
 \ll (\delta+L^{-1})\frac{X\Sf(h)}L
\end{equation}
with a constant independent of $\delta$. This includes squares of
primes. No other composite contributes positively. Since $0\le f\le1$,
the unweighted prime count is at least $A_h$ minus this cost.

By Lemma~\ref{masslemma}, $\sqrt Y/2^b=\sqrt2\lambda X$ and
$\log Y=2L+O(1)$, the main term of $A_h$ is bounded below by a
positive constant times $X\Sf(h)/L$ independently of $\delta$ once
$X$ is sufficiently large for fixed $\delta$. Choose $\delta$ first
so that the term proportional to $\delta$ in \eqref{balanced} is less
than half this lower bound, then let $X$ be large. The $O(X/L^4)$
error is negligible by the uniform lower bound on $\Sf(h)$. This
proves \eqref{stepbound} using Lemma~\ref{product} for the second
inequality. The only distinguished integer is the one obtained in
Lemma~\ref{progression}.

For the final assertion let $Q(k)=k(k+1)+p$ and $\lambda=1/4$.
We bound the count for which both $Q(k)$ and $p-k-i$ are prime,
separately for $i=0,1$. In this range $p-k-i\asymp X$. At an odd
prime $\ell$ the quadratic has $e(\ell)$ roots with $h=4p-1$,
by completing the square. For $\ell\nmid p(p+2)$, the linear test
adds one further excluded class because
$Q(p)=p(p+2)$ and $Q(p-1)=p^2$.

Apply Lemma~\ref{sieve} on $\mathcal K(X)$ with $5\le\ell<X^{1/1000}$
and $J=X^{1/100}$. The failure density is at most $3/\ell$, the mean
logarithm is at most $3L/1000+O(1)$, and the progression remainder
$O(3^{\omega(j)})$ gives a total error $O(X^{1/50+o(1)})$. Relative
to the quadratic product, each additional root supplies a factor
$1-1/(\ell-e(\ell))\le1-1/\ell$. The product of these factors is
\[
 \ll L^{-1}\prod_{\ell\mid p(p+2)}(1-1/\ell)^{-1}
 \ll L^{-1}\log L .
\]
For the second inequality split at $L^2$, applying Mertens below
and using $O(L)$ prime divisors above. By \eqref{singleproduct},
omitting the bounded factor at $3$, the two unwanted counts together
are
$\ll X\Sf(h)(\log L)/L^2+X^{1/50+o(1)}=o(X\Sf(h)/L)$.
Subtracting them proves the additional assertion.
\end{proof}

\section{Comparison with shorter square steps}\label{smaller}

We finish by isolating the significance of $k\asymp p$ in the proof.
A second moment for incidences lets one reach smaller powers of $p$
with a weaker estimate for exceptional shifts. In this section we use
only the earlier theorem of Baier and Zhao \cite{BZ}.

\begin{proposition}\label{shorter}
Fix $1/2<\theta<1$ and finitely many rules $Q_i=k^2+a_i p+c_i$
as in \eqref{rules}. Put $P_0=P$ and $P_{j+1}=P_j^{2\theta}$.
For all sufficiently large $P$ there are sets of primes in
$[P_j,2P_j]$ with exceptional counts $\ll_A P_j/\log^A P_j$ for
every $A>0$, each retained prime having
$\gg P_j^\theta/\log^2 P_j$ retained successors per rule with
$k\asymp P_j^\theta$.
\end{proposition}

\begin{proof}
Write $P$ for a current scale, $K=P^\theta$ and $L=\log P$ here.
The corollary \cite[(2.3) and the following remarks]{BZ} at output
scale $z=K^2$ and shift ceiling $C P$ gives, for any fixed $A,B>0$,
\[
 \sum_{z<k^2+t\le2z}\Lambda(k^2+t)
 =\mathfrak S_{\infty}(t)\sum_{z<k^2+t\le2z}1+O_B(K/L^B)
\]
except for $O_{A,B}(P/L^A)$ positive $t\le CP$. The roots $k$ here
are positive and $\mathfrak S_{\infty}(t)$ is their odd singular
product $\prod_{\ell>2}(1-\jac{-t}{\ell}/(\ell-1))$, bounded below
by $\gg1/L$ for $t\asymp P$ as recorded there. Choose $C$ to cover
the given shifts. The required inequalities
$z^{1/2+\varepsilon}\le CP\le z/2$ hold for sufficiently small fixed
$\varepsilon>0$ because $1/2<\theta<1$. Each $t=a_i p+c_i\asymp P$
has $\asymp K$ possible $k$, all comparable to $K$. Square outputs
give at most $\tau(t)$ choices by $(m-k)(m+k)=t$, and unrestricted
higher powers contribute $O(K^{2/3}\log K)$ integers. Thus taking
$B=3$ gives at least $2cK/L^2$ prime children per rule outside
$O_A(P/L^A)$ parents. The constant $c>0$ may be fixed independently
of $A$.

Apply the finite truncation and backward construction of
Section~\ref{descent} with threshold $\lfloor cK/L^2\rfloor$.
Suppose $\epsilon K^2$ children were discarded, and $M$ parents
lose at least $cK/L^2$ children for a fixed rule. Let $r(q)$ count
all incidences at $q$ from those parents in the prescribed interval.
Two distinct parents contributing to the same child satisfy
\[
 (k-l)(k+l)=a_i(p'-p).
\]
For each such pair there are $O_{a_i}(\tau(|p'-p|))$ choices.
The bound $\sum_{n\le P}\tau(n)^2\ll PL^3$ follows from
$\tau(n)^2\le\tau_4(n)$, where $\tau_4$ counts ordered products of
four positive integers, by summing reciprocals of three factors.
For each fixed parent, Cauchy--Schwarz bounds the sum over the others
by $O(M^{1/2}P^{1/2}L^{3/2})$. The diagonal costs $O(MK)$.
A further Cauchy--Schwarz on the discarded children gives
\[
 (MK/L^2)^2\ll\epsilon K^2\sum_q r(q)^2
 \ll\epsilon K^2(MK+M^{3/2}P^{1/2}L^{3/2}).
\]
For $M>0$ bounding by twice the larger term yields
\begin{equation}\label{collision}
 \frac MP\ll \epsilon L^4\frac KP+\epsilon^2 L^{11}.
\end{equation}
Take any $A>11$ and use the initial exceptional estimate with exponent
$A+1$. If $\epsilon\le(\log K^2)^{-A}\le L^{-A}$ then
\eqref{collision} is $o(L^{-A})$, since $K/P=P^{\theta-1}$.
After summing over the finite family the backward induction therefore
retains a discarded fraction at most $L^{-A}$ for all sufficiently large
scales depending on $A$. At smaller scales the implied constant may be
enlarged. The initial test uses the actual number of prime children,
so the construction itself is independent of $A$. Intersecting over
finite terminal depths as before proves the result.
\end{proof}

For $K\asymp P$ the first term in \eqref{collision} no longer gives
this induction. The stronger distribution of exceptions in
Proposition~\ref{step} is what allows the linear offset and quadratic
growth in Theorem~\ref{main}.

\section*{Verification and provenance}

The accompanying Lean~4 library proves a discrete version of the
pruning argument, including the bound on incoming multiplicity,
stabilization at finite levels, adaptive choice and the implication
for linked rows. The interval inclusions are formalized for $\lambda=1$ and
$\lambda=1/4$ at integer scales. For the linked rows the formal reduction
starts with an explicit bound on two signed differences and the shortfall
of a main term after subtracting the costs of exceptional semiprimes and
unwanted linear primes.
The supplement includes a kernel proof by trial division for four
explicit linked rows. The analytic one-step estimate, its exceptional-set
bounds, and their application at all sufficiently large scales remain
outside this formalization.
Theorem~\ref{main} therefore has no complete machine-checked proof here.
The \href{https://github.com/quadwuas-code/sun-simultaneous-primes/tree/main/formal}{supplement}
lists the proved statements and the remaining obligations.

Sami Gashi initiated and directed the investigation of Sun's conjecture,
proposed studying cancellation among intermediate prime factors and
extending the method to other polynomials, and directed the subsequent
proof checks. OpenAI Codex was used extensively to develop the arguments,
search the literature, draft the text and write the verification code.
The text is primarily AI-generated. The results are presented for
independent mathematical review.

\end{document}